\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}
\title[Selected divisors]{Selected divisors and a finite certificate\\for the reciprocal Mersenne target $1/2$}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{19 December 2026 \quad Version 4\quad DOI \href{https://doi.org/10.5281/zenodo.25426216}{10.5281/zenodo.25426216}}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Selected Divisors and a Finite Certificate for the Reciprocal Mersenne Target 1/2},pdfauthor={C. M. Hong}}

\begin{document}

\begin{abstract}
We certify that the greedy expansion of $1/2$ with weights $(2^d-1)^{-1}$ survives through $2^{54}+80$ steps. After 128 initial choices, 49 endpoint tests suffice. Two implementations agree on every endpoint. The proof uses only elementary divisor estimates. Separately, Lau's prime-factor bound lets us cover each large interval $[N,2N]$ with two tests using a bounded number of prefix digits. This controls the size of each test but leaves its outcome open. Finite survival does not imply an infinite representation.
\end{abstract}

\maketitle

\section{The interval argument}
Erd\H{o}s problem 257 \cite{EP} asks whether every infinite subsum of $\sum_{d\ge1}(2^d-1)^{-1}$ is irrational. Finite sums have odd reduced denominator. Thus $1/2$ would be a counterexample if it survived forever.
Write $w_d=(2^d-1)^{-1}$, $T_d=\sum_{i>d}w_i$, $E=T_0$, and let $K$ be the set of Boolean subsums. The step-$n$ greedy test rejects if the remainder lies strictly between $T_n$ and $w_n$. Otherwise skip or take as appropriate. Indeed $T_n=\sum_{a\ge1}2^{-an}/(2^a-1)<w_n$, and feasibility at every step is equivalent to membership in $K$ since the tails tend to zero. Let $K_N$ denote survival through step $N$ in $[0,E]$.

For integers $y>m\ge1$ define
\[
 C_m(y)=\sum_{i\ge1}2^{-i}\#\{d\mid y+i:m<d<y+i\}.
\]
We use the binary reading of a first failure from twinheterodox \cite[\S2]{Twin}, particularly equations (3)--(6) and the ensuing period observation. We keep the known prefix separate and use the endpoint $y=2n-1$ available for the original weights. Let $\langle z\rangle$ be the representative of $z\bmod1$ in $(0,1]$, so $\langle0\rangle=1$.
\begin{lemma}\label{cap}
Suppose $x$ has passed through $m$ with selected sum $P$. If it first fails at $n>m$ and $n\le y<2n$, then
\[
                    \langle 2^y(x-P)\rangle<C_m(y).
\]
Thus the reverse weak inequality rules out all first failures in
$[\lfloor y/2\rfloor+1,y]$ above $m$.
\end{lemma}
\begin{proof}
Adjoin $n$ to the selected indices strictly between $m$ and $n$, calling the resulting set $I$. Then
\[
 0<e=2^y\Big(\sum_{d\in I}w_d-(x-P)\Big)
 <2^y(w_n-2^{-n}).
\]
Expand each $w_d=\sum_{a\ge1}2^{-ad}$. The terms at places through $y$ become integral. The remaining terms sum to
$R=\sum_{i\ge1}2^{-i}\#\{d\in I:d\mid y+i\}\le C_m(y)$
because $d\le n\le y$. The copies of $w_n$ after its first remain entirely inside $R$ since $y<2n$, so $R>e$. Now $R-e$ is positive and congruent to $2^y(x-P)$ modulo one. This proves the strict inequality even when the fractional part is zero.
\end{proof}

\section{What a bound on all divisors can show}\label{lau}
Let $\tau(v)$ count the positive divisors of $v$ and $\Omega(v)$ the prime factors with multiplicity. We need the following interval consequence of Lau \cite[Proposition 5.1]{Lau}. There are absolute constants $A,C>0$ such that for every sufficiently large real $X$, some integer $u\in[X,2X]$ satisfies
\begin{equation}\label{lauEq}
                        \tau(u+k)\le A k^C\quad(k\ge2).
\end{equation}
In detail, Lau constructs a random integer supported on $[X,2X]$ for which the probability of $\Omega(u+k)>C_0\log k$ is less than $6/(\pi^2 k^2)$ for each $2\le k\le X^{1/100}$. The sum of these bounds is at most $1-6/\pi^2<1$, giving one simultaneous choice. For larger $k$, $u+k\le 2k^{100}+k$, so $\Omega(u+k)\le\log_2(u+k)\ll\log k$. Now use $\tau(v)\le 2^{\Omega(v)}$. The certificate in Section~\ref{halfnew} does not use \eqref{lauEq}.

\begin{lemma}\label{bounded}
For every sufficiently large $n$ there is a $y\in[n,2n)$ with $C_4(y)\ll1$. Nevertheless there is an absolute $B$ and there are arbitrarily large $n$ with a dyadic target $x$ first failing at $n$, its first four choices zero, and a position $n\le y<2n$ with $12\mid y$, $2^yx\in\Z$ and $C_4(y)\le B$.
\end{lemma}
\begin{proof}
For the first assertion take $X=n-2$ and $y=u+2$. The sum is at most $A\sum_{j\ge1}(2+j)^C2^{-j}$.
For the second assertion choose $y=u+s$, $1\le s\le420$, so that
\[
 y\equiv0\pmod {12},\quad y\equiv-1\pmod5,\quad y\equiv-2\pmod7.
\]
The Chinese remainder theorem gives such an $s$, and the bound now uses $420+j$. Put $n=y/2+1$, $P_*=w_5+w_7$ and $x=2^{-y}\lfloor2^y(P_*+w_n)\rfloor$. The fractional parts contributed by $w_5,w_7$ sum to $\theta=16/31+32/127$. The next contribution is $1/(4(1-2^{-n}))$, bringing the sum strictly between one and two for large $n$. Hence
\[
 x-P_* = 2^{-n}+\frac{3652}{3937}4^{-n},\qquad
 T_n\le 2^{-n}+\frac{4^{-n}}{3(1-2^{-n})}<x-P_*<w_n .
\]
This puts $x$ inside the gap at $n$ following exactly the choices 5 and 7. For each earlier step, the remaining selected weights together with $x-P_*$ are nonnegative, and their sum after the prescribed digit is at most the corresponding full tail: the selected weights belong to indices below $n$ and $0<x-P_*<w_n$ can be bounded by the available weight at $n$. Hence every earlier decision is feasible and its prescribed digit is unique. This gives the first failure asserted.
\end{proof}

A small example puts a numerical restriction on any proposed replacement of the constant one. For $x=117301/2^{21}$, the selected indices before the first failure at 15 are $5,6,8,9,10,11,12,13,14$. At $y=21$ we have
\[
               1.00942<C_4(21)<1.00943.
\]
The file \texttt{verify54.py} compares the remainder with the preceding bounds for $T_n,w_n$ and sums 56 terms, bounding the omitted part by $(21+56+2)2^{-56}$. Thus a uniform exclusion with threshold $1.01$ fails. Neither example rules out every smaller increase, an asymptotic threshold near one, or a special argument for a single fixed target. The targets in Lemma~\ref{bounded} vary with $y$.

\section{An interval test retaining the selected divisors}\label{selected}
Write $e_d$ for the Boolean choices of a prefix. For $y>J\ge1$ put $b=\lfloor(y+J)/2\rfloor$ and define
\[
 s(t)=\sum_{\substack{d\mid t\\d<t}}e_d,\qquad
 S_J(y)=\sum_{j=1}^J2^{-j}s(y+j),\qquad
 U_J(y)=\sum_{j>J}2^{-j}\tau(y+j).
\]
In $S_J$ every digit index is at most $b$. An upper bound for $U_J$ is $2(\lfloor\sqrt{y+J}\rfloor+3)2^{-J}$ by $\tau(v)\le2\sqrt v$ and $\sqrt{y+J+k}\le\lfloor\sqrt{y+J}\rfloor+1+k$, since $\sum_{k\ge1}k2^{-k}=2$.

\begin{theorem}\label{specific}
If $x$ survives through $b$ and first fails in $(b,y]$, then
\[
           0<\langle 2^y x-S_J(y)\rangle < U_J(y).
\]
In particular, when $2^y x$ is integral, the selected sum must lie strictly below an integer within the indicated error whenever $U_J(y)<1$.
\end{theorem}
\begin{proof}
Let $n$ be the first failure. Adjoin $n$ to the selected indices below $n$. As in Lemma~\ref{cap}, the scaled overshoot $e$ is positive and strictly smaller than $2^y(w_n-2^{-n})$. In the geometric expansion through $y+J$, all proper divisors after place $y$ are at most $b<n$. Thus the first $J$ tail terms give exactly $S_J(y)$. The rest $R$ contains every copy of $w_n$ after its first because $2n>y+J$. Consequently
\[
           0<R-e<U_J(y),\qquad R-e\equiv 2^y x-S_J(y)\pmod1 .
\]
The least positive representative is no larger than $R-e$. This proves the assertion. For this first-failure argument one can also use $n2^{-J}$ in place of $U_J(y)$ since at most $n$ indices contribute at any one place.
\end{proof}

\paragraph{An elementary baseline.}
Starting from depth $m$, take $J=\lceil(\log_2 m)/2\rceil+4$ and $y=2m-J$. Then $b=m$ and $U_J(y)<1$ for large $m$. One test thus covers $(m,2m-J]$. This falls slightly short of doubling. No single interval $(b,y]$ with $J\ge1$ can contain both $N$ and $2N$, since $y\ge2N$ implies $b\ge N$. Two successive elementary tests starting at $N-1$ cover $[N,2N]$ for large $N$. Lau's input lets us keep $J$ fixed and bound the number of queried digits independently of $N$.

\begin{corollary}\label{two}
For each sufficiently large fixed integer $J$ and all sufficiently large $N$, two test intervals $(b,y]$ cover $[N,2N]$. At each endpoint we have
\[
 U_J(y)\ll J^C2^{-J},\qquad \sum_{j=1}^J\tau(y+j)\ll J^{C+1},
\]
with absolute constants. The endpoints can be chosen independently of $x$.
\end{corollary}
\begin{proof}
Call $z$ good if $\tau(z+j)\le A(J+1+j)^C$ for every $j\ge1$. Applying \eqref{lauEq} with $X=n-J-1$ and setting $z=u+J+1$ gives a good $z$ in $[n,2n-J-1]$ for each large $n$. Call $y$ admissible if it satisfies the same bounds with $2J+1+j$ in place of $J+1+j$. Each of $z,z+1,\ldots,z+J$ is admissible.

Choose the largest admissible $y_1$ in $[N,2N-J-1]$. It exists and $y_1\ge N+J$. Indeed, if a good $z$ there is below $N+J$, use $z+J$ for $N\ge3J+1$. Its test covers $N$ through $y_1$. Next take a good $z$ for $n=y_1+1$. Maximality gives $z\ge2N-J$. Put $y_2=\max(z,2N)$, which is admissible. If $y_2=z$ then $z\le2y_1+1-J$ gives $\lfloor(y_2+J)/2\rfloor\le y_1$. Otherwise the same inequality follows from $y_1\ge N+J$. The second test therefore covers $y_1+1$ through $2N$. Summing the admissibility bounds with and without the geometric weights gives the estimates.
\end{proof}
This counts digit queries only. Finding the endpoints and obtaining the digits can still be expensive. Failure requires a small residue at a covering endpoint. An upper bound on the number of divisors does not determine that residue.

\section{A sparse certificate for one half}\label{halfnew}
\begin{theorem}[Finite computation]\label{halfresult}
For the original weights, $1/2$ survives through depth
\[
                 2^{54}+80=18\,014\,398\,509\,482\,064 .
\]
\end{theorem}
\begin{proof}
\noindent\textbf{Induction.}
Exact rational subtraction verifies the first 128 digits, with remainder in $(0,2^{-d}]$ after digit $d$. Start with $m=128$ and for $i=6,\ldots,54$ take $y=2^i+80$. Then $y+80\le2m$, with equality after the first test. Compute the least nonnegative residue
\[
  V_y=\left(-\sum_{j=1}^{80}2^{80-j}s(y+j)\right)\bmod 2^{80}.
\]
All 49 checks give $V_y>y$. In particular $V_y$ is positive, so the representative in Theorem~\ref{specific} equals $V_y/2^{80}$. A first failure at $m<n\le y$ would require $V_y<n\le y$. This proves survival through $y$ and allows the update $m=y$. The smallest residue is $37\,248\,228\,816\,090\,425\,231\,819$ at $y=144$.

\paragraph{Conditional digit recovery.}
In the spirit of the carry calculation in \cite{Hong}, we recover digits without listing the full prefix. Each computed bit at $d$ means that if survival holds through $d$, the bit is $e_d$. For $d>128$ both rules below query only proper divisors at places at most $d+80$, all strictly below $d$. Induction on the digit index justifies the conditional bits. Each endpoint uses only indices at most $m$, where survival is already proved.

For the first rule take $d>128$, $H=80$, and put
\[
 z=\left(-\sum_{j=0}^{H-1}2^{H-1-j}s(d+j)\right)\bmod 2^H.
\]
The scaled remainder just before $d$ is
$r=2^{d-1}(1/2-\sum_{a<d}e_aw_a)$.
Expansion of the selected terms gives $r\equiv z2^{-H}-E'\pmod1$, where $0\le E'\le L2^{-H}$. One may take $L=d-1$ or $L=2(\lfloor\sqrt{d+H}\rfloor+4)$ by the divisor bound. The program checks
\[
             z>L,\qquad (z-2^{H-1})\bmod 2^H>L .
\]
Indeed these tests suffice. The fractional part is at least $2^{-H}$ and $0\le r\le 2^{d-1}T_{d-1}<1+2^{1-d}$, so there is no integer ambiguity. The second test separates $r$ from $1/2$, with $r>1/2$ exactly when $z>2^{H-1}$. Under survival through $d$, skipping gives $r\le2^{d-1}T_d$. This last quantity is slightly \emph{above} $1/2$, but its excess is less than $2^{-d}$, whereas on the upper side $r-1/2\ge2^{-H}$. Taking $d$ gives $r\ge 2^{d-1}w_d>1/2$. Thus $e_d={\bf1}_{z>2^{H-1}}$.

For the second rule take $d>128$ and $H=64$ or $72$. Write
\[
 \rho_d=2^d\left(1/2-\sum_{a\le d}e_aw_a\right)=I_d-U,\qquad
 I_d=2I_{d-1}-s(d)-e_d,
\]
where $I_d$ includes the integer terms through place $d$ and $U$ is the positive tail from the selected weights. Set $W=\sum_{j=1}^{H}2^{H-j}s(d+j)$. Since $d+H<2d$, proper divisors at these places are below $d$. Thus $W\le 2^HU\le W+L$ with $L=2(\lfloor\sqrt{d+H}\rfloor+4)$, or any larger bound. Both implementations require
\[
                  0<W\bmod 2^H<2^H-L.
\]
It follows that $\lceil U\rceil=\lfloor W/2^H\rfloor+1$ and $\lceil U\rceil-U\ge2^{-H}$. Since $0\le\rho_d\le2^dT_d<1+2^{-d}$, necessarily $I_d=\lceil U\rceil$. Hence $e_d=(\lceil U\rceil+s(d))\bmod2$.

\paragraph{Quotient rows.}
Put $D=2^{54}$, $B=D/Q$. Compute all digits through $B+80$. For $1\le q<Q$ store only the digits at $\lfloor D/q\rfloor+j$ for $1\le j\le80$. Process rows in descending dyadic groups. For $c=\lfloor D/q\rfloor$, enumerate the pairs $rv=c+j$, $2\le r\le v$, $1\le j\le160$. Add the bits at $r,v$ to the count, counting a square once. The omitted divisor 1 has bit zero. The smaller factor lies in the dense table. If $v>B+80$, dividing by $r\ge2$ gives
\[
           \lfloor D/(qr)\rfloor<v\le\lfloor D/(qr)\rfloor+80.
\]
Indeed $\lfloor c/r\rfloor=\lfloor D/(qr)\rfloor$. Thus $2q\le qr<Q$ and the bit is in an earlier group. Power-of-two rows and the dense table supply every endpoint.

\paragraph{Reproduction.}
The supplied C program \texttt{half\_deep.c} uses $Q=2^{24}$, updates dense counts by multiples and requires both digit rules to agree with $H=80,64$ respectively. The separate C++ replay \texttt{blocks.cpp} uses $Q=2^{23}$ and only the second rule with $H=72$. It enumerates divisor pairs even for the dense part, in blocks ending at most at $2m-80$ when the preceding depth is $m$. Thus all required factors are available. For fast division by $r$, multiplying $c$ by $\lfloor 2^{64}/r\rfloor$ and taking the high word underestimates $\lfloor c/r\rfloor$ by at most one since $c<2^{64}$. An integer comparison corrects the estimate.

Both codes correct square roots by integer comparisons. The C dense counters fit in 16 bits because the count omits 1 and the number itself, and $2\lfloor\sqrt{2^{30}+160}\rfloor-2=65534$. All other counts fit in 32 bits by the same bound at $D+160$. The rolling carry computation needs only the low $H+1$ bits, and the endpoint calculation only the low 80 bits. Unsigned reductions preserve these bits.

The two programs agree at all 49 endpoints. Table~\ref{table} lists the eight beyond the earlier $2^{46}+80$ calculation. The accompanying files contain all residues. The script \texttt{verify54.py} checks the seeds, coverage, agreement and margins. This proves the finite assertion.
\end{proof}
\begin{table}[ht]
\centering\small
\caption{Last eight endpoint residues in hexadecimal.}\label{table}
\begin{tabular}{rrl}
\toprule
$i$ & $2^i+80$ & $V_y$\\
\midrule
47 & 140\,737\,488\,355\,408 & \texttt{a8698c7ac6db10e9f9a7}\\
48 & 281\,474\,976\,710\,736 & \texttt{523bbd3b4111ae606c38}\\
49 & 562\,949\,953\,421\,392 & \texttt{e89c0f91bbaeaa41a0e7}\\
50 & 1\,125\,899\,906\,842\,704 & \texttt{c36165ed1be5edd1d8a8}\\
51 & 2\,251\,799\,813\,685\,328 & \texttt{dbbaacdf67ff524c379d}\\
52 & 4\,503\,599\,627\,370\,576 & \texttt{298c00665f7429945ac0}\\
53 & 9\,007\,199\,254\,741\,072 & \texttt{a13bfb5b6da0be72ca7f}\\
54 & 18\,014\,398\,509\,482\,064 & \texttt{2f132936fddb98aa1d9c}\\
\bottomrule
\end{tabular}
\end{table}

\section*{Computations and attribution}
The first extension to $2^{54}+80$ and the C implementation came from a separate AI-assisted review. The C++ replay uses the same quotient-row principle. Both runs test a finite claim. The agreement gives no uniform estimate for later residues. An earlier version of the argument appeared in the author's counting manuscript. The archive provides source code, endpoint lists and replay instructions.
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}